\documentclass[11pt,a4paper]{article}
\usepackage[margin=24mm,top=26mm,bottom=25mm,headheight=15pt,headsep=10mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,xcolor,fancyhdr,hyperref}
\definecolor{ink}{HTML}{142D45}
\definecolor{sea}{HTML}{006964}
\definecolor{light}{HTML}{EFF6F5}
\definecolor{slate}{HTML}{465E71}
\hypersetup{colorlinks=true,urlcolor=sea,linkcolor=sea,
 pdftitle={Optimal window parities for binary reconstruction from unordered end counts}}
\newcommand{\sect}[1]{\par\medskip{\large\sffamily\bfseries\color{sea}#1}\par\nobreak}
\newcommand{\topic}[1]{{\sffamily\bfseries\color{ink}#1}\enspace}
\newcommand{\pc}[1]{\texttt{\small #1}}
\newcommand{\pair}[2]{\{\!\{#1,#2\}\!\}}

\newcommand{\B}{\{0,1\}}
\newcommand{\paperhead}[1]{{\LARGE\sffamily\bfseries\color{ink}#1\par}\vspace{3pt}}
\newcommand{\boxnote}[1]{\par\smallskip\begingroup\setlength{\fboxsep}{10pt}%
\noindent\colorbox{light}{\parbox{\dimexpr\linewidth-2\fboxsep\relax}{#1}}\par\endgroup\smallskip}
\begin{document}
{\fontsize{24}{28}\selectfont\sffamily\bfseries\color{ink}
Optimal window parities for binary\\reconstruction from unordered end counts\par}
\vspace{2pt}
\textbf{Abstract.} Suppose we count the ones in each prefix and each suffix of a binary word, then lose the labels identifying which end was read. We give an optimal set of extra bits that determines the word up to reversal. Each bit is the parity of a count of contiguous windows. Exactly four fixed Boolean rules work for all word lengths. The proof gives a decoder and counterexamples for every other rule. The ambiguity count underlying the bound is due to Ye and Elishco~[1].

\sect{1 \quad What the measurements contain}
For a word $x=x_1\cdots x_n\in\B^n$, write $P_i=\sum_{j=1}^i x_j$, $T=P_n$ and $S_i=T-P_{n-i}$. Its \emph{deck} is the list $D_i=\pair{P_i}{S_i}$ for $0\le i\le n$, where double braces denote an unordered pair with multiplicity. Reversal exchanges the two counts.

Call $i$ a \emph{start} if $1\le i\le \lfloor n/2\rfloor$, $P_{i-1}=S_{i-1}$ and $P_i\ne S_i$. List the starts as $s_1<\cdots<s_e$. They can be read from the deck alone. Set $m=\max(0,e-1)$.

For a fixed function $f\colon\mathbb N\to\B$, one extra bit at length $\ell$ is
\[
  B_f(x,\ell)=\bigoplus_{i=0}^{n-\ell} f(P_{i+\ell}-P_i),\qquad 1\le\ell\le n .
\]
Here $\oplus$ means addition modulo two. All overlapping windows are counted. The weight of a window is its number of ones.

\boxnote{\topic{Theorem.} The deck together with the bits at \emph{all} positive lengths determines every finite binary word up to reversal if and only if
\[
                    f(t+2)=1-f(t)\qquad(t\ge 0).
\]
For every such $f$, it suffices to read the $m$ lengths
\[
                     \ell_j=n-s_1-s_j,\qquad 2\le j\le e .
\]
On each realizable deck, these bits give a bijection from reversal classes onto $\B^m$. Any fixed-width label that distinguishes these classes needs at least $m$ bits.}

When $e<2$ the list is empty. Otherwise the lengths are distinct and positive since $s_1<s_j\le n/2$. For $n=0$ the only word is empty and no lengths are available. The equivalence quantifies over all $n$ simultaneously.

\sect{A concrete choice}
The values $f(0),f(1)$ determine the rule. Its repeating four-bit pattern is one of $0011$, $0110$, $1001$ or $1100$. The choice $0011$ gives $f(w)=\lfloor w/2\rfloor\bmod 2$. At each requested length, count how many windows have weight congruent to $2$ or $3$ modulo $4$ and report whether that number is odd.

\topic{A one-bit example.}
Take \texttt{010101} and \texttt{011001}, two members of the deck in [1, Example V.9]. Both have starts $1,3$, so the selected length is $6-1-3=2$. In the first word every adjacent pair has weight one. In the second, exactly one pair has weight two. The rule $0011$ separates the words with a single bit.

\newpage
\paperhead{Why just two windows decide the next bit}
\sect{2 \quad First disagreement}
Consider two words $x,y$ with the same deck. Write $P,S$ for the counts of $x$ and $Q,R$ for those of $y$. All four paths begin at zero, end at $T$ and take steps of size zero or one.

\topic{A first mismatch starts a run.}
Suppose $b$ is the least index with $P_b\ne Q_b$. Then $S_b=Q_b$ and $R_b=P_b$. If $b>n/2$, equality of the ordered counts at $n-b<b$ would force equality at $b$ by complementation. Thus $b\le n/2$.

At depth $b-1$ the two ordered pairs agree. Write them as $(u,v)$. At depth $b$ their two distinct entries occur in opposite orders, so both entries must lie in
$\{u,u+1\}\cap\{v,v+1\}$. This forces $u=v$. Consequently $b$ is a start and $|P_b-S_b|=1$. The argument applies equally to the first mismatch with the reversal of $y$.

\topic{Choose the orientation.}
If the words are inequivalent under reversal, both first mismatches exist. They are distinct since $P_i$ always equals $Q_i$ or $R_i$. After reversing $y$ if needed, let
\[
     a=\min\{i:P_i\ne R_i\}<b=\min\{i:P_i\ne Q_i\}.
\]
For $i<a$ all four counts agree. At $a$ the ordered pairs agree and their entries differ. Thus $a=s_1$, and $b$ is a later start.

\sect{3 \quad The exceptional pair}
Deleting $i$ letters from the left and $j$ from the right leaves a window of weight
$W_x(i,j)=T-P_i-S_j$. Fix $k=i+j$, so the window length is $n-k$. Pair the splits $(i,j)$ and $(j,i)$, counting a diagonal split just once.

If $i,j<b$, the ordered end data agree at both indices. If either index is less than $a$, its end counts tie, so exchanging the two counts at the other index merely permutes the paired weights. These two cases cover every split with $k<a+b$. At $k=a+b$ the only uncovered pair is $\{a,b\}$.

Let $u=\min(P_a,S_a)$ and $v=\min(P_b,S_b)$. At each of these depths the larger count exceeds the smaller by one. The orientation agrees at $a$ and switches at $b$. When both smaller counts are on the same side, the two splits both delete $u+v+1$ ones. When the smaller counts are on opposite sides, the splits delete $u+v$ and $u+v+2$ ones respectively. With $t=T-u-v-2$, the exceptional weights therefore change as follows.
\[
       \boxed{\quad\pair{t}{t+2}\quad\longleftrightarrow\quad\pair{t+1}{t+1}\quad}
\]
The diagonal was already covered since $(a+b)/2<b$. The integer $t$ is nonnegative because it is an actual window weight of one word. Thus all longer lengths have identical weight multisets, and the two parities at length $n-a-b$ differ by $f(t)\oplus f(t+2)$. This proves sufficiency under the two-step condition. Reversal preserves every window multiset, so the measurements are well defined on reversal classes.

\topic{Why the lengths can be fixed in advance.}
The first mismatch $b$ depends on the two words under comparison. But it must lie in the list of later starts, and every entry in that list is visible before a single parity is read. Taking all of those lengths covers every possible first mismatch.

\newpage
\paperhead{Sharpness and an explicit decoder}
\sect{4 \quad Why every other rule fails}
Fix $t\ge0$ with $f(t)=f(t+2)$. Set $h=t+3$ and concatenate blocks to form
\[
 \begin{aligned}
 x&=10\,1^t\,\mathbf{10}\,1^t\,10,\\
 y&=10\,1^t\,\mathbf{01}\,1^t\,10 .
 \end{aligned}
\]
Both have length $2h$ and weight $2h-3$. Their zeros lie at $2,h+1,2h$ and $2,h,2h$ respectively. The words are different, and each starts with $1$ and ends with $0$, ruling out a reversal.

The ordered end pairs differ only at $h$, where $(h-1,h-2)$ is exchanged with $(h-2,h-1)$. Their decks coincide. At every depth $i<h$ except $1$, the two ends of either word have equal weights. A split involving $h$ and giving positive window length must pair it with some $i<h$. By the pairing argument only $\{1,h\}$ matters. Its length is $h-1=t+2$, and its weights are $\pair{t+1}{t+1}$ for $x$ and $\pair{t}{t+2}$ for $y$. Even there the two bits agree. This proves necessity even when \emph{all} lengths are available.

\sect{5 \quad How to realise any prescribed bit string}
Start with the path $L_i=\min(P_i,S_i)$, read directly from the deck. It is a valid prefix path since a pointwise minimum of two nondecreasing paths with steps at most one has the same properties. Its suffix count $T-L_{n-i}$ equals $\max(P_i,S_i)$, so it has the desired deck. Write $C$ for the current path, initially $L$, and $C_i^*=T-C_{n-i}$.

Process the later starts $b=s_2,\ldots,s_e$ in increasing order. If the current bit at length $n-s_1-b$ is wrong, make the simultaneous update
\[
        C'_i=\begin{cases}
           C_i^* & b\le i\le n-b,\\
           C_i   & \text{otherwise}.
        \end{cases}
\]
The two paths agree at $b-1$ and by reflection at $n-b+1$, so both joins are valid. The interval is reflection symmetric. Hence the update preserves the deck and first changes the prefix at $b$. It keeps the orientation at $s_1$.

Indeed, the first mismatch with the reflected new path is at $s_1$, and the first direct mismatch is at $b$. Sections 2 and 3 imply that this update toggles the desired bit and leaves every longer length unchanged. At the end, successive differences of $C$ spell the decoded word. The argument works for every assignment, even if it did not come from a supplied word.

The lower counts alone are sufficient input to the decoder. Indeed, at depth $i$ the missing upper count is $T-L_{n-i}$, and $T=L_n$. This identity recovers all the starts. The decoder only consults the target bits at their selected lengths.

\topic{Optimality.}
The construction realises all $2^m$ bit strings. Section 3 gives uniqueness up to reversal for each. Thus $M$ distinct labels can suffice on this deck only when $M\ge 2^m$. The label need not be invariant under reversal, since choosing one representative per class suffices for the bound. Taking $M=2^B$ proves $B\ge m$ for any fixed-width encoding, including one using other measurements. \hfill$\square$

\newpage
\setlength{\parskip}{3pt}
\paperhead{An example and the scope of the result}
\sect{6 \quad Four possibilities distinguished by two bits}
For the alternating word $0101010101$ the end pairs are $\pair{\lfloor i/2\rfloor}{\lceil i/2\rceil}$ at every depth. The starts are $1,3,5$. We use lengths $6$ and $4$ and the rule $0011$. A string of digits in a weight column lists the sorted counts of ones in the windows, including repetitions.

\begin{center}
\renewcommand{\arraystretch}{1.2}
\begin{tabular}{@{}lccc@{}}
\toprule
Representative & Weights at length 6 & Weights at length 4 & Bits $(B_6,B_4)$\\
\midrule
\texttt{0101010101}&\texttt{33333}&\texttt{2222222}&\texttt{11}\\
\texttt{0101100101}&\texttt{33333}&\texttt{1222223}&\texttt{10}\\
\texttt{0110011001}&\texttt{23334}&\texttt{2222222}&\texttt{01}\\
\texttt{0110101001}&\texttt{23334}&\texttt{1222223}&\texttt{00}\\
\bottomrule
\end{tabular}
\end{center}
For example, the last row has four qualifying windows of length six and six of length four. Both counts are even. All four words have the same deck, and the table exhausts its reversal classes.

\sect{7 \quad Relation to earlier work}
Ye and Elishco [1, \S V, Corollary V.8] characterise the words with a common prefix--suffix composition multiset. The lengths are the sums of the two symbol counts, so their data determine our deck and conversely. Each independent interval of unequal counts begins at a start in the first half, with the reflected interval determined. Thus their formula gives $2^e$ words. When $e=0$ the unique word is palindromic. Otherwise reversal has no fixed point, giving $2^{e-1}$ classes. The information bound follows already from this result.

Acharya et al.\ [2] and Gupta and Mahdavifar [3] study reconstruction from all substring compositions. Chen [4] constructs codes for erroneous end compositions. Here every binary word is allowed. The extra observations use one fixed weight rule at a deck-dependent set of lengths. Our contribution is the explicit parity selection attaining the bound, the decoder and the classification via the three-zero obstruction.

\sect{8 \quad Formal scope}
Lean 4.35.0 checks the proof using \pc{Init}. The deletion index is $k=n-\ell$. Theorems \pc{classification} and \pc{four\_rules} treat integer tests modulo two on nonnegative weights. Theorems \pc{word\_recovery}, \pc{decode\_correct}, \pc{fixed\_deck}, \pc{attain} and \pc{minimum\_bits} cover the letters, decoder, class separation, existence and bound. The formal bound counts selected indices. By \pc{selected\_iff}, these are exactly $s_1+s_j$ for $j>1$, without repetition since the list filters a range. This gives $m$ in the notation above.

{\small\raggedright
\textbf{References}\par
[1] Z. Ye and O. Elishco. \href{https://arxiv.org/abs/2208.14963v2}{Reconstruction of a Single String from a Part of its Composition Multiset}. arXiv:2208.14963v2 (2022).\par
[2] J. Acharya, H. Das, O. Milenkovic, A. Orlitsky and S. Pan. \href{https://arxiv.org/abs/1403.2439}{String Reconstruction from Substring Compositions}. arXiv:1403.2439 (2014).\par
[3] U. Gupta and H. Mahdavifar. \href{https://arxiv.org/abs/2201.09955}{A New Algebraic Approach for String Reconstruction from Substring Compositions}. arXiv:2201.09955 (2022).\par
[4] Z. Chen. \href{https://arxiv.org/abs/2503.12342}{Coding Methods for String Reconstruction from Erroneous Prefix-Suffix Compositions}. arXiv:2503.12342 (2025).\par}
{\footnotesize\color{slate}AI disclosure. AI developed the result, proof and Lean formalisation under human direction and assisted with drafting and verification.}
\end{document}